\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[a4paper,textwidth=155mm,textheight=248mm,centering,headsep=7mm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
 pdfauthor={Shuaipu Cheng},pdftitle={Both spectral edges of Kloosterman matrices from one random parameter}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\title[Spectral edges from one random parameter]{Both spectral edges of Kloosterman matrices from one random parameter}
\author{Shuaipu Cheng}
\address{Wuhan University}
\email{2025202010032@whu.edu.cn}
\date{}
\begin{document}
\begin{abstract}
We form a rectangular matrix of normalized Kloosterman sums by evaluating at distinct translates of a single random field element. If the aspect ratio tends to $y$ in $(0,1]$ and the column count $n$ tends to infinity with $\log n=o(\sqrt{\log p})$, the extreme singular values after division by $\sqrt n$ converge in probability to $1+\sqrt y$ and $1-\sqrt y$. The empirical covariance law converges to the Marchenko--Pastur distribution. The conclusions hold simultaneously for polynomially many prescribed arrays, including arrays sampled from a single interval of length at least $p^{1/2+\epsilon}$. Using the fixed-column monodromy results of Song and Yue, we obtain the same conclusions for the rank-six correlation kernel in bounded prime gap estimates, even after one dilation is fixed. The proof compares growing moments with those of independent traces of Haar symplectic matrices.
\end{abstract}
\maketitle

\section{Sampling an entire matrix at one point}

Let $p$ tend to infinity through primes and let $e_p(t)=\exp(2\pi i t/p)$ on $\mathbb F_p$. Set
\[
 J_p(t)=p^{-1/2}\sum_{u\in\mathbb F_p^\times} e_p(u+t/u).
\]
Fix $m\le n$, write $y_n=m/n$, and take $mn$ distinct shifts $d_{ij}$ in $\mathbb F_p$. Our first matrix is
\begin{equation}\label{fold}
 X_{ij}=J_p(x+d_{ij}),\qquad 1\le i\le m,\quad 1\le j\le n .
\end{equation}
Only $x$ is sampled. For example, $d_{ij}=(i-1)n+j$ arranges a single run of consecutive values in rows of length $n$. In particular there is no independent choice of a starting point for each row. We ask how close the two extreme singular values are to those of a matrix with independent entries.

For a probability measure $\nu$ on $\mathbb F_p$ define
\begin{align*}
 L_+(\nu)&=\sum_{t\in\mathbb F_p}\left|\sum_x\nu(x)e_p(tx)\right|,\\
 L_\times(\nu)&=\sum_{\chi}\left|\sum_{x\ne0}\nu(x)\chi(x)\right|
 \quad\text{if }\nu(0)=0 .
\end{align*}
The second sum runs over multiplicative characters. Set $L_\times=+\infty$ if $\nu(0)>0$. Write $L=\min(L_+,L_\times)$ and
\begin{equation}\label{range}
 R=\log(\sqrt p/L),\qquad n\to\infty,\quad
 y_n\to y\in(0,1],\quad (\log n)^2=o(R),\quad R\to\infty.
\end{equation}
For a real $m\times n$ matrix $X$ let $s_1\ge\cdots\ge s_m$ be the singular values of $X/\sqrt n$, and $\mu_X=m^{-1}\sum_{i=1}^m\delta_{s_i^2}$. Define $a_y=(1-\sqrt y)^2$, $b_y=(1+\sqrt y)^2$ and
\[
 d\mu_y(t)=\frac{\sqrt{(b_y-t)(t-a_y)}}{2\pi y t}\,1_{(a_y,b_y)}(t)\,dt .
\]

\begin{theorem}\label{first}
Under \eqref{range}, for $x$ of law $\nu$ the matrix \eqref{fold} satisfies
\begin{equation}\label{concl}
 s_1\longrightarrow 1+\sqrt y,\qquad s_m\longrightarrow1-\sqrt y,\qquad
 \mu_X\longrightarrow\mu_y
\end{equation}
in probability, with weak convergence for measures. More precisely for every fixed $\eta>0$, $D>0$ and continuous $f:[0,\infty)\to\mathbb R$, the probability that
\[
 |s_1-1-\sqrt y|+|s_m-1+\sqrt y|
 +\left|\int f\,d\mu_X-\int f\,d\mu_y\right|>\eta
\]
is $O_{\eta,D,f,y}(n^{-D})$ for all sufficiently large $p$, uniformly over the shifts. The same conclusion holds simultaneously for any prescribed collection of at most $n^A$ arrays of the same shape for fixed $A$, using the same $x$.
\end{theorem}

The arrays must be chosen before sampling. Distinctness is imposed within each array, with arbitrary overlap across arrays. Allowing repeated columns within an array would make the lower edge fail immediately for $y<1$ if all columns were identical.

The uniform law on $\mathbb F_p$ has $L_+=1$. On an arithmetic progression of length $H\le p$ with nonzero step, the geometric sum bound gives $L_+\ll(p/H)\log(2p)$ by summing $\min(1,p/(2H|t|))$ over nonzero least absolute frequencies after rescaling. On a multiplicative coset of size $H$, orthogonality gives $L_\times=(p-1)/H$. Thus for either sampling rule with $H\ge p^{1/2+\epsilon}$ it suffices that $\log n=o(\sqrt{\log p})$.

\subsection*{The local kernel in prime gap estimates}
Write $G=\mathbb F_p^\times$ and define
\begin{align}
 K_p(z)&=p^{-1}\sum_{u,v\in G} e_p(u+v+z/(uv)),\nonumber\\
 C_p(A,B)&=\sum_{h\in G} K_p(Ah)\overline{K_p(Bh)} e_p(h).
 \label{kernel}
\end{align}
Since $\overline{K_p(z)}=K_p(-z)$, changing $h$ to $-h$ shows $C_p$ is real. It occurs at nonzero frequency in the primitive sixth trace of Song and Yue \cite[Lemma 8.25]{SY} and in the EDGE note \cite[Lemma 5.4]{EDGE}. We use the frequency-one convention, with no correction to the raw sum.

\begin{theorem}[Using the local input in Section~\ref{six}]\label{second}
Let $(v_{ij},B_{ij})\in G^2$ be pairwise distinct ordered pairs and assume $\nu(0)=0$. Under \eqref{range} the conclusions of Theorem~\ref{first} hold for
\begin{equation}\label{kernelmat}
 X_{ij}=p^{-1/2} C_p(v_{ij}x,B_{ij}).
\end{equation}
In particular fix distinct $r_i\in G$ and distinct $s'_j\in G$, and $a,b\in G$. For independent uniform $u,v\in G$ the result holds for
\begin{equation}\label{physical}
 X_{ij}=p^{-1/2}C_p\left(\frac{av}{u^2r_i},\frac{bu}{v^2s'_j}\right)
\end{equation}
when $\log n=o(\sqrt{\log p})$, uniformly even conditional on $bu/v^2$ taking any prescribed nonzero value.
\end{theorem}

Indeed, given $bu/v^2=z$, the variable $v$ is uniform on $G$, and $av/u^2=ab^2z^{-2}v^{-3}$ is uniform on a coset of index at most three. Apply \eqref{kernelmat} with $v_{ij}=1/r_i$ and $B_{ij}=z/s'_j$. The entire second dilation may thus be held fixed.

\subsection*{Comparison with earlier work}
Jiang, Liu and Xi \cite{JLX} study a sample covariance law for short sums of Kloosterman angles using independent rows associated with different primes. Here one prime and one sample determine all entries. Pouly \cite{Pouly} studies singular values for matrices of classical Kloosterman sums at ratios on two progressions, including much longer ranges and fixed trace moments. Our sampling, dimension range and two edge limits differ. Song and Yue \cite{SY} prove a sixth trace bound for the shared matrix over much larger sets of labels, including squarefree moduli. Our rank-six application uses their local geometry and treats smaller matrices over prime fields. It gives no improvement to a bound on gaps between primes.

The mechanism behind both results is that only logarithmically many tensor factors are needed to exclude spectral outliers. We record the dependence on the number of factors in a trace function estimate of the type studied by Fouvry, Kowalski and Michel \cite{FKM}. The comparison ensemble has a dimension-free concentration inequality. Applying the comparison to an even power of a centred covariance matrix treats both spectral edges with the same test.

\section{A comparison criterion for both edges}\label{comparison}

Let $Z$ be an $m\times n$ matrix with independent copies of a bounded real variable $\xi$ of mean zero and variance one. We assume that for every size and every real $1$-Lipschitz function $F$ of the entries in Euclidean distance,
\begin{equation}\label{conc}
 \mathbb P(|F(Z)-\mathbb EF(Z)|>t)\le 2\exp(-ct^2)
 \quad(t>0)
\end{equation}
for a fixed $c>0$. The arithmetic applications use $\xi=\operatorname{tr} U$ for Haar $U$ in $\mathrm{USp}(r)$, $r=2$ or $6$. Here $r$ is the dimension of the defining complex representation. These traces are real, bounded by $r$, and have the required first two moments by irreducibility and character orthogonality. Since $|\operatorname{tr}(U-V)|\le\sqrt r\,\|U-V\|_{\rm HS}$, concentration on products of compact classical groups \cite[Theorem 5.17]{M} gives \eqref{conc}.

Use $W(X)=XX^{\mathsf T}/n$ and $T_f(X)=m^{-1}\operatorname{tr} f(W(X))$. Products of entries may repeat the same position.

\begin{proposition}\label{transfer}
Suppose $X$ is real, $m/n\to y\in(0,1]$ and for all $d\ge1$ and positions $e_1,\ldots,e_d$,
\begin{equation}\label{mom}
 \left|\mathbb E\prod_{\ell=1}^d X_{e_\ell}
       -\mathbb E\prod_{\ell=1}^d Z_{e_\ell}\right|\le B^d e^{-R}
\end{equation}
with a fixed $B\ge1$. If $n,R\to\infty$ and $(\log n)^2=o(R)$, then the conclusions of Theorem~\ref{first} hold. For each fixed failure exponent and tolerance it suffices to have \eqref{mom} up to a suitable constant times $\log n$.
\end{proposition}

\begin{proof}
We first exclude outliers. Put
\[
 Q(X)=W(X)-(1+y_n)I_m .
\]
For any positive integer $k$, expansion in monomials gives
\begin{equation}\label{coeff}
 |\mathbb E\operatorname{tr} Q(X)^{2k}-\mathbb E\operatorname{tr} Q(Z)^{2k}|
 \le e^{-R}(2+B^2m)^{2k}.
\end{equation}
Indeed $\operatorname{tr} W^j$ has nonnegative coefficients with sum $m^j$ for $j\ge1$, as evaluation at the all-ones matrix shows. The constant term cancels. Apply \eqref{mom} and the binomial theorem.

For $k=\lceil K\log n\rceil$ with fixed $K>0$,
\begin{equation}\label{norm}
 \big\|\,\|Q(Z)\|_{\rm op}\,\big\|_{L^{2k}}\le 2\sqrt y+o(1).
\end{equation}
To see this, use the Bai--Yin limits \cite{BY} for the largest and smallest singular values of $Z/\sqrt n$. At $y=1$ the lower limit zero also follows directly from the Marchenko--Pastur law \cite{MP}. The two singular values are $1/\sqrt n$-Lipschitz in the entries of $Z$. By \eqref{conc} their deviations from their means have $L^s$ norms $O(\sqrt{s/n})$ for $s\ge1$, by integration. Thus their means converge to the same limits, and convergence holds in $L^{4k}$. Squaring and using H\"older gives convergence of the endpoint eigenvalues in $L^{2k}$. The operator norm of $Q(Z)$ is the maximum of their absolute deviations from $1+y_n$, proving \eqref{norm}.

For $\epsilon>0$, Markov's inequality and \eqref{coeff} now give
\begin{equation}\label{out}
 \mathbb P\{\|Q(X)\|_{\rm op}>2\sqrt y+\epsilon\}
 \le m\left(\frac{2\sqrt y+o(1)}{2\sqrt y+\epsilon}\right)^{2k}
 + e^{-R}\left(\frac{2+B^2m}{2\sqrt y+\epsilon}\right)^{2k}.
\end{equation}
Given $D$, choose $K$ large enough for the first term to be $O(n^{-D})$. The second is $\exp(-R+O_K((\log n)^2))$. This proves the outer bounds at both ends.

\subsection*{Mass near the edges}
We next show that for each fixed polynomial $P$ and each fixed positive integer $l$,
\begin{equation}\label{test}
 \mathbb E |T_P(X)-\mathbb ET_P(Z)|^{2l}\ll_{P,l} n^{-2l}+e^{-R}n^{O_{P,l}(1)} .
\end{equation}
For $Z$, replace $P(s^2)$ on $s\ge0$ by $g(s)=P(\min(s,3)^2)$. For real matrices $U,V$ of the same shape, the sum of squared differences of their ordered singular values is at most $\|U-V\|_{\rm HS}^2$. This follows by applying the Hoffman--Wielandt inequality to the symmetric block matrices with off-diagonal blocks $U,U^{\mathsf T}$ and $V,V^{\mathsf T}$ and zero diagonal blocks. By Cauchy--Schwarz the average of $g$ on the singular values of $Z/\sqrt n$ is $O_P((mn)^{-1/2})$-Lipschitz in $Z$. Its centred $2l$-th moment is $O_{P,l}(n^{-2l})$ by \eqref{conc}, with constants allowed to depend on $y$. The replacement differs from the original only on an event of probability $O(e^{-c'n})$ by \eqref{conc} and convergence of the largest singular value in mean. Bounded entries give polynomial growth there. This proves the first term in \eqref{test} for $Z$. The centred even power is a polynomial of bounded degree with sum of absolute coefficients at most a fixed power of $n$, by the coefficient count used in \eqref{coeff}. Hence \eqref{mom} gives \eqref{test}.

By \cite{MP} and the same truncation, $\mathbb ET_P(Z)\to\int P\,d\mu_y$. Taking $l$ large proves the required probability bound for each fixed tolerance. On the event that the eigenvalues lie in $[0,9]$, polynomial approximation there gives the result for any fixed continuous $f$. Its complement is covered by \eqref{out}. Finally choose nonnegative continuous test functions supported just inside each end of $[a_y,b_y]$ with strictly positive $\mu_y$ integrals. Each such interval contains an eigenvalue except with probability $O(n^{-D})$. Together with \eqref{out} this proves both limits for the singular values by continuity of the square root. A union bound with exponent increased by $A$ proves the simultaneous assertion.
\end{proof}

\section{Uniform mixed moments of trace functions}\label{finite}

We specify the geometric assumptions for the comparison. Fix a prime $\ell\ne p$ and a complex embedding of the coefficient field. For each entry position $e$ suppose we are given a sheaf $\mathcal F_e$ of fixed even rank $r$, lisse and pointwise pure of weight zero on an open subset of $\mathbb A^1$ over $\mathbb F_p$. Suppose the number of omitted geometric points and the Swan conductors there and at infinity are bounded by a constant $C$. Use the following two conditions.

\begin{enumerate}
\item For each set of distinct positions the direct sum on the common open has geometric monodromy the product of the standard $\mathrm{Sp}_r$ groups, one for each position.
\item The real entry function $X_e(x)$ is bounded by $C$ everywhere and on its open satisfies
\begin{equation}\label{approx}
 X_e(x)=\alpha_e\,t_e(x)+O(Cp^{-1/2}),\qquad
 t_e(x)=\operatorname{tr}(\operatorname{Frob}_x\mid\mathcal F_e),
 \quad |\alpha_e|=1 ,
\end{equation}
with a phase independent of $x$. Values never sampled may be assigned bounded values. The implied constant here can be absorbed in $C$.
\end{enumerate}

\begin{lemma}\label{geom}
Under these conditions, for $x$ of law $\nu$ the estimate \eqref{mom} holds with $e^{-R}=L/\sqrt p$, $B$ depending only on $r,C$, and $\xi$ the trace of a Haar matrix in $\mathrm{USp}(r)$.
\end{lemma}
\begin{proof}
We give the conductor count because bounds with unspecified dependence on $d$ do not suffice for \eqref{out}. Fix a monomial with distinct positions $e$ of multiplicities $a_e$ and $\sum_e a_e=d$. Denote its independent expectation by
\[
 M=\prod_e\int_{\mathrm{USp}(r)}(\operatorname{tr} U)^{a_e}\,dU .
\]
We claim that for every additive character $\chi$ on $\mathbb F_p$ and every multiplicative character on $G$, with $\Omega$ the respective domain,
\begin{equation}\label{twist}
 \left|\sum_{x\in\Omega}\chi(x)\left(\prod_e X_e(x)^{a_e}-M\right)\right|
 \le B_0^d\sqrt p .
\end{equation}

Work on the common open inside the domain of the character. Removing the other points costs $O(dC_1^d)$ by boundedness, with constants depending only on $C,r$. Since the entries are real, replace the $a_e$ factors at each position by $\lceil a_e/2\rceil$ copies of $\alpha_e t_e$ and $\lfloor a_e/2\rfloor$ copies of its complex conjugate. The total error is $O(d C_1^d\sqrt p)$ by telescoping \eqref{approx}. Purity means conjugate traces are represented by duals. Apart from scalar phases, the product times $\chi$ is the trace of the resulting tensor product $\mathcal V$ with the associated Artin--Schreier or Kummer character sheaf.

Consider first the untwisted tensor. If some $a_e$ is odd, the central $-I$ of that factor rules out invariants and $M=0$. If all $a_e$ are even the phases cancel, and the dimension of geometric invariants is $M$ by compact character integration and Zariski density. Arithmetic Frobenius acts trivially on this space. Indeed on each summand it normalizes the standard symplectic group. Such a normalizer preserves the alternating form up to scalar by Schur's lemma, hence is a scalar times a symplectic matrix over the algebraic closure. The scalar cancels between equal numbers of standard and dual factors, and the symplectic part fixes the invariants.

For a nontrivial twist there are no geometric invariants. Otherwise the untwisted representation would contain the inverse character as a line. The product of symplectic groups has no nontrivial algebraic characters and the twisting character is geometrically nontrivial. These arguments also give the coinvariants since the representations are semisimple on the geometric group, including the finite character twist. Consequently the degree-two compact support term is $pM$ in the untwisted case and zero otherwise.

The rank of $\mathcal V$ is $r^d$. Its common open omits $O_C(d+1)$ points of $\mathbb P^1$. At each point the largest upper ramification break is bounded by $\max(C,1)$, since groups above that break act trivially on every tensor factor, including the character. Thus the sum of Swan conductors is $O_C((d+1)r^d)$. The Grothendieck--Ogg--Shafarevich formula, with $H_c^0=0$ and $\dim H_c^2\le r^d$, gives
\[
 \dim H_c^1\ll_C (d+1)r^d.
\]
The trace formula and Deligne's weight bound \cite{D} give an error $O_C((d+1)r^d\sqrt p)$. Subtracting the constant $M$ over the full domain changes the main term by at most $|M|$ in the trivial multiplicative case. This proves \eqref{twist}, increasing $B_0$ to absorb the polynomial in $d$.

Fourier inversion of $\nu$ on the additive group divides the bound by $p$ and multiplies it by $L_+$. On $G$ it divides by $p-1$ and multiplies by $L_\times$ when applicable. Taking the better estimate gives the lemma.
\end{proof}

\subsection*{Proof for translated Kloosterman sums}
The normalized rank-two Kloosterman sheaf has geometric group $\mathrm{SL}_2=\mathrm{Sp}_2$, is pure of weight zero on $G$, and has nontrivial tame unipotent monodromy at zero and Swan conductor one at infinity \cite{Katz,FKM}. Its trace agrees with $J_p$ up to sign there. At zero $J_p(0)=-p^{-1/2}$. The translates $x\mapsto x+d_{ij}$ therefore satisfy the individual assumptions.

For clarity, distinct translates give the full geometric product even for a growing list. At $-d_{ij}$ inertia is trivial on every other summand and contributes a nontrivial unipotent to this one. The Zariski closure of its powers contains a one-parameter unipotent subgroup supported in that factor. The joint group projects onto the full $\mathrm{SL}_2$ there, so conjugating this subgroup gives the whole factor by simplicity of the Lie algebra. Repeating at each point proves the product assertion. Lemma~\ref{geom} and Proposition~\ref{transfer} now prove Theorem~\ref{first}.

\section{One random dilation for the correlation kernel}\label{six}

We state explicitly the external input for Theorem~\ref{second}. It is drawn from the preprint \cite[Lemmas 8.14, 8.15, 8.21 and 8.22]{SY}. Its proof is not required for Theorem~\ref{first} and is not repeated here.

\medskip
\noindent\textit{Fixed-column input.}
For $p\ge7$ and $B\in G$ there is a lisse rank-six sheaf $\mathcal E_B$ on $\mathbb G_m$, pure of weight zero with uniformly bounded conductor. Write $t_B$ for its trace and $\kappa_p=1+p^{-1}+p^{-2}$. For $A\ne0$ the fixed-column realization is
\begin{equation}\label{input}
 C_p(A,B)+\kappa_p=\epsilon_p\sqrt p\,t_B(A)+b_p(B),
 \qquad |\epsilon_p|=1,\quad |b_p(B)|\ll1.
\end{equation}
For any finite collection of distinct pairs $(B,v)$, the joint geometric group of the pullbacks $[v]^*\mathcal E_B$ by $x\mapsto vx$ is the full product of the corresponding $\mathrm{Sp}_6$ groups.
\medskip

The last assertion concerns the joint geometric group itself. A fixed-length estimate with a constant depending arbitrarily on the length would not imply Lemma~\ref{geom}. In the proof of Theorem~\ref{second} we use this input as stated, without any assumption on uniformity of a higher correlation estimate from \cite{SY}.

\begin{proof}[Proof of Theorem~\ref{second}]
For the position $(i,j)$ take $[v_{ij}]^*\mathcal E_{B_{ij}}$. Dilation preserves the conductor bounds. Divide \eqref{input} by $\sqrt p$ to get \eqref{approx}, with error $O(p^{-1/2})$ uniformly even when $v_{ij}x=B_{ij}$. Purity bounds each normalized entry by $6+O(p^{-1/2})$. We can assign zero at the unused point $x=0$. Distinctness of the ordered pairs is precisely the product hypothesis of Lemma~\ref{geom}. Apply that lemma and Proposition~\ref{transfer}. The conditional computation following the theorem then proves the claim for \eqref{physical}.
\end{proof}

\subsection*{A normalization check}
The scale in \eqref{kernelmat} can also be checked directly without any sheaf estimate. Let $U=(K_p(Ah))_{A,h\in G}$, let $\mathbf 1$ be the vector of ones, and put $D=\operatorname{diag}(e_p(h))_{h\in G}$. For the matrix $\mathcal C=(C_p(A,B))_{A,B\in G}$ we have
\begin{equation}\label{gram}
 \mathcal C=UDU^*,\qquad U^*U=pI-\kappa_p\mathbf 1\mathbf 1^*.
\end{equation}
Indeed, on the multiplicative character basis $U$ sends the vector $\chi$ to $\overline\chi$ times $p^{-1}\tau(\chi)^3$, where $\tau(\chi)=\sum_{u\in G}\chi(u)e_p(u)$. The squared modulus is $p$ on nontrivial characters and $p^{-2}$ on the trivial one, giving \eqref{gram}. Thus
\[
 \frac1{p(p-1)^2}\sum_{A,B\in G}|C_p(A,B)|^2
 =\frac{p^2(p-1)-2p\kappa_p(p-1)+\kappa_p^2}{p(p-1)^2}
 =1+O(p^{-1}),
\]
by expanding $\operatorname{tr}(D U^*U D^*U^*U)$ and using $\sum_{h\in G}e_p(h)=-1$.

The same argument gives an exact boundary case for the edge theorem.

\begin{proposition}\label{full}
For $p\ge7$ the singular values of $\mathcal C$ consist of $p$ repeated $p-3$ times and
\[
 \frac{\sqrt{\kappa_p^2+4/p}+\kappa_p}{2},\qquad
 \frac{\sqrt{\kappa_p^2+4/p}-\kappa_p}{2}.
\]
Every $m$ by $n$ submatrix formed by deleting rows and columns has largest singular value $p$ if $m+n>p+1$.
\end{proposition}
\begin{proof}
Both $U^*$ and $U$ expand norms by $\sqrt p$ on subspaces of codimension one and have norm $\sqrt p$. Imposing the two conditions successively in $UDU^*$ therefore gives a subspace of dimension at least $p-3$ on which the norm is multiplied by $p$. This is a top right singular subspace since $\|\mathcal C\|_{\rm op}\le p$. The two remaining singular values have product $p^{-1}$ by $|\det\mathcal C|=\det(U^*U)=p^{p-4}$. Their squared sum is $\kappa_p^2+2/p$ by the preceding calculation, proving the formula. Restricting the input to the chosen columns and requiring the output to vanish off the chosen rows imposes at most $(p-1-n)+(p-1-m)$ further linear conditions. The stated inequality leaves a nonzero vector.
\end{proof}

For the full square matrix the normalized largest singular value is consequently $\sqrt{p/(p-1)}$. A dilation of all row labels only permutes the rows. The limit two for sparse square arrays cannot persist up to full size.

\section{The dimension restriction and a sixth moment}

The cost of the comparison can be read off before taking any limit. For fixed $j\ge1$, Lemma~\ref{geom} and the coefficient count yield
\begin{equation}\label{fixed}
 \left|\mathbb E T_{t^j}(X)-\mathbb E T_{t^j}(Z)\right|
 \le B^{2j}m^{j-1}L/\sqrt p .
\end{equation}
Here $T_{t^j}$ denotes the normalized trace of the $j$-th power of $W$. For the physical dilations this gives a leading term in a polynomial range for the sixth trace, without the logarithmic restriction \eqref{range}.

\begin{corollary}\label{sixth}
Assume the fixed-column input, $m/n\to y\in(0,1]$, $n\to\infty$ and $n=o(p^{1/4})$. For $X$ as in \eqref{physical}, uniformly in $z\in G$,
\[
 \frac{\mathbb E[\operatorname{tr}((XX^{\mathsf T})^3)\mid bu/v^2=z]}{mn^3}
 =1+3y+y^2+o(1).
\]
\end{corollary}
\begin{proof}
The conditional law gives $L\le3$. Take $j=3$ in \eqref{fixed}. The independent expectation converges to the third moment of $\mu_y$ by the truncation argument in Proposition~\ref{transfer}. Substitution $t=1+y-2\sqrt y\cos\theta$ gives this moment as
\[
 \frac2\pi\int_0^\pi(1+y-2\sqrt y\cos\theta)^2\sin^2\theta\,d\theta
 =1+3y+y^2 .
\]
\end{proof}

For both edges one needs $k$ at least a sufficiently large multiple of $\log n$ in \eqref{out}. The absolute coefficient bound then consumes an exponential in $(\log n)^2$. Obtaining an edge limit at a fixed positive power of $p$ would require a different estimate for the accumulated errors. The full-size example shows why some restriction must remain.

\subsection*{Provenance}
The local question arose from the author's work as \texttt{csp233} on formal identities for the EDGE project in Goldbach Proofs, including \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/commit/f2c5f14055c3106d363e3236fb01397bf3f5ce3a}{expansion of the sixth trace} and \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/commit/ad2aef78975aa40c4e46d69dde1e737d53f99bd1}{its nonnegativity}. The local kernel and the earlier sixth trace estimates belong to the cited sources.

\subsection*{AI assistance}
OpenAI Codex (GPT-6) generated the principal arguments and most of the text. It was also used to search the literature, check the proofs in a separate pass and prepare the manuscript. The new results here have not been formally verified in Lean.

\end{document}